\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\Z}{\mathcal{Z}}
\newcommand{\Rna}{R^{\mathrm{na}}}

\title{Selective Learning with Two Models:\\ The Non-Adaptive Excess Risk Is of Order $\log\log n/\log n$}
\hypersetup{pdftitle={Selective Learning with Two Models: The Non-Adaptive Excess Risk Is of Order loglog n / log n},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In selective learning, a learner observes a sequence of $n$ data points one by one, chooses at some time a window of future data points together with one model from a class $\LL$, and is compared with the best model of $\LL$ for that window. The data sequence is arbitrary. A learner is non-adaptive if it fixes the window before seeing the data. For non-adaptive learners the previous best bounds on the expected excess risk are $O((\log\log|\LL|+\log\log n)/\log n)$ from above and $\Omega(\min\{\log\log|\LL|/\log n,1\})$ from below. For two models they leave a factor $\log\log n$ between $O(\log\log n/\log n)$ and $\Omega(1/\log n)$, which was stated as an open problem. We close this gap: with $M=\lceil\log_2n\rceil+2$, every non-adaptive learner has excess risk at least $(\log_2(M+2)-4)/(6144\,(M+2))=\Omega(\log\log n/\log n)$ on some sequence, already for two models. Together with the known bounds, the minimax excess risk of non-adaptive learners is $\Theta(\min\{(\log\log|\LL|+\log\log n)/\log n,\,1\})$ for all $|\LL|\ge2$ and $n\ge4$. The hard sequences come from a random binary tree whose node values form a Markov chain that either doubles or returns to zero. On such a sequence every window lies, with probability about $2^{-k}$, in a part where the two models differ by about $2^k/\log n$ and the sign of the difference is independent of the past; each of the order of $\log\log n$ values of $k$ contributes equally to the excess risk. Learners that choose the window depending on the data are not covered.
\end{abstract}

\section{Introduction}

In \emph{selective learning}, a learner watches a data stream of known length $n$ and has to act once: at a time of its choice it selects a window of future data points and one model from a class $\LL$, and this model is then used on the whole window. The performance is measured by the \emph{excess risk}, the difference between the average loss of the chosen model on the window and the smallest average loss of a model of $\LL$ on the same window. No assumption is made on the data except that they are fixed in advance. The problem was introduced in~\cite{QV19} as an extension of selective prediction~\cite{Dru,QV19}, where the average of a sequence over a window is predicted, and was studied in detail in~\cite{src}. That a small excess risk is possible at all rests on the freedom to choose the time scale of the window: a bounded sequence cannot fluctuate strongly on all of its about $\log n$ scales.

A learner is \emph{non-adaptive}~\cite{src} if it decides the window before seeing the data; the model may depend on everything observed before the window. The main algorithm of~\cite{src} is of this type and has expected excess risk
\begin{equation}\label{eq:upper}
O\Big(\frac{\log\log|\LL|+\log\log n}{\log n}\Big)
\end{equation}
for every class $\LL$ and every sequence of length $n$ \cite[Theorem~1]{src}. In the other direction, every non-adaptive learner has excess risk
\begin{equation}\label{eq:lower}
\Omega\Big(\min\Big\{\frac{\log\log|\LL|}{\log n},\,1\Big\}\Big)
\end{equation}
on some instance \cite[Theorem~2, case~(1)]{src}. The two bounds match if $\log|\LL|$ is at least a fixed positive power of $\log n$. For smaller classes they do not. In particular, for two models the bounds are $O(\log\log n/\log n)$ and $\Omega(1/\log n)$, and closing this gap, also when only non-adaptive algorithms are considered, is stated as an open problem in~\cite[Section~1.4]{src}.

\paragraph{Results.}
We show that the upper bound is optimal for non-adaptive learners. The setting is defined precisely in Section~\ref{sec:prelim}.

\begin{theorem}\label{thm:main}
Let $n\ge1$ and $M=\lceil\log_2n\rceil+2$, and let $m\ge2$. There is a class $\LL$ of $m$ models such that for every non-adaptive learner there is a data sequence of length $n$ on which its expected excess risk is at least
\[
\frac{\log_2(M+2)-4}{6144\,(M+2)} .
\]
For $n\ge2^{60}$ this is at least $\log_2\log_2n/(20000\,\log_2n)$.
\end{theorem}

The learner may be randomized: the window may be random as long as it is independent of the data, and the model may depend on the whole past and on further randomness. The bound is positive for $n>2^{12}$. For $m=2$ the hard sequences are given by two loss sequences $(1-D_s)/2$ and $(1+D_s)/2$ with $D_s\in[-1,1]$.

For $m\ge2$ and $n\ge4$ let $\Rna_n(m)$ be the minimax expected excess risk of non-adaptive learners, that is, the infimum over all non-adaptive learners of the supremum over all classes $\LL$ of $m$ models (known to the learner) and all data sequences of length $n$. Theorem~\ref{thm:main}, \eqref{eq:upper} and~\eqref{eq:lower} determine it up to a constant factor.

\begin{corollary}\label{cor:theta}
For all $m\ge2$ and $n\ge4$, with absolute constants,
\[
\Rna_n(m)=\Theta\Big(\min\Big\{\frac{\log_2\log_2m+\log_2\log_2n}{\log_2n},\,1\Big\}\Big).
\]
\end{corollary}

So the term $\log\log n$ in the upper bound of~\cite{src} is needed for non-adaptive learners, also for two models. Table~\ref{tab:bounds} compares the bounds.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Non-adaptive learners & Two models & $|\LL|\ge2$ models\\
\midrule
upper bound \cite{src} & $\log\log n/\log n$ & $(\log\log|\LL|+\log\log n)/\log n$\\
previous best lower bound \cite{src} & $1/\log n$ & $\log\log|\LL|/\log n$\\
lower bound, this paper with \cite{src} & $\log\log n/\log n$ & $(\log\log|\LL|+\log\log n)/\log n$\\
\bottomrule
\end{tabular}
\caption{Bounds on the minimax excess risk of non-adaptive learners, up to constant factors and truncation at $1$.}
\label{tab:bounds}
\end{table}

\paragraph{Idea of the proof.}
Only the difference $D_s$ of the two losses matters. We generate it by a binary tree with about $n$ leaves, up to a constant factor, in which the value of each node is the average of the values of its two children. So the value of a node is the average of $D$ over the corresponding block. A simple construction would let the value change by $\pm1/\log n$ at each level with a sign that cannot be predicted; this makes a learner lose about $1/\log n$ at each scale. We use the permitted range $[-1,1]$ in a better way. Put $x_0\approx1/\log n$. A node with value $0$ has children $\pm x_0$, and a node with value $y\ne0$ has children $2y$ and $0$, in random order. A run of doublings survives $k$ levels with probability $2^{-k}$, so the value $\pm2^kx_0$ appears on a given level with probability about $2^{-k}$, and the largest values are rarely reached. The sign of a run is drawn at its beginning. If at every step the first child was the zero child, a learner that has seen everything before the block has no information on the sign. Then, whichever model it chooses, it loses about $2^kx_0$ with probability $1/2$. The contribution $2^{-k}\cdot2^kx_0=x_0$ is the same for all $k$, and there are about $\log_2(1/x_0)\approx\log\log n$ possible values of $k$.

\paragraph{Scope and limits.}
The lower bound is for learners that fix the window, that is, its start and its length, independently of the data. Learners that choose the start or the length depending on the data are not covered. For them, with two models, the order of the excess risk remains between $1/\log n$ and $\log\log n/\log n$: the upper bound is again~\eqref{eq:upper}, and a lower bound of order $1/\log n$, valid for all learners, is proved in~\cite[Theorem~5]{look}. The constants in Theorem~\ref{thm:main} are small and not optimized. To our knowledge, no lower bound of order larger than $1/\log n$ was known before for two models.

\paragraph{Related work.}
For selective prediction of the mean of a bounded sequence with squared error, the optimal order is $1/\log n$ \cite{Dru,QV19}. For large classes, $|\LL|\ge n^{\omega(\log\log n)}$, the lower bound~\eqref{eq:lower} is proved in~\cite{src} for adaptive learners as well. The bandit version of selective learning, where in each round only the reward of one queried arm is observed, is studied in~\cite{look} under the name lookahead identification. A learner with full information can simulate a learner with bandit feedback. Therefore Theorem~\ref{thm:main} also applies to that problem, with at least two arms, for learners that fix the window independently of the rewards.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Selective learning~\cite{src}.}
Let $\Z$ be a set of labelled data points. A model is identified with its loss function $\ell:\Z\to[0,1]$, and $\LL$ is a finite class of models. A sequence $z=(z_1,\dots,z_n)\in\Z^n$ is fixed at the beginning. The learner knows $n$ and $\LL$ and observes $z_1,z_2,\dots$ one by one. After some number $t\in\{0,\dots,n-1\}$ of observations it specifies a window length $w\in\{1,\dots,n-t\}$ and a model $\hat\ell\in\LL$. The window consists of the rounds $t+1,\dots,t+w$, and the excess risk is
\[
\frac1w\sum_{i=1}^w\hat\ell(z_{t+i})-\min_{\ell\in\LL}\frac1w\sum_{i=1}^w\ell(z_{t+i}) .
\]
We consider its expectation over the randomness of the learner.

\begin{definition}[\cite{src}]
A learner is \emph{non-adaptive} if it decides the window $(t,w)$ before seeing the data sequence. The window may be random; the model $\hat\ell$ may depend on $(t,w)$, on $z_1,\dots,z_t$ and on internal randomness.
\end{definition}

\paragraph{The class.}
For $m\ge2$ let $\Z=[-1,1]\cup\{p_3,\dots,p_m\}$ with $m-2$ extra points $p_i$. Let $\ell_1(x)=(1-x)/2$ and $\ell_2(x)=(1+x)/2$ for $x\in[-1,1]$ and $\ell_1(p_i)=\ell_2(p_i)=1$ for all $i$. For $3\le i\le m$ let $\ell_i(p_i)=0$ and $\ell_i=1$ elsewhere. These are $m$ different models. We only use sequences $z=D=(D_1,\dots,D_n)\in[-1,1]^n$. On them $\ell_3,\dots,\ell_m$ have the largest possible loss $1$ in every round, so a learner that never chooses them, and chooses $\ell_1$ instead, has at most the same excess risk. We may therefore assume that $\hat\ell\in\{\ell_1,\ell_2\}$. With $\bar D=\frac1w\sum_{i=1}^wD_{t+i}$, the average losses of $\ell_1$ and $\ell_2$ on the window are $(1-\bar D)/2$ and $(1+\bar D)/2$, so the excess risk is
\begin{equation}\label{eq:loss}
\max\{-\bar D,0\}\ \text{ if }\hat\ell=\ell_1,\qquad \max\{\bar D,0\}\ \text{ if }\hat\ell=\ell_2 .
\end{equation}

\section{The random instance}\label{sec:inst}

Let $n\ge1$ and $M=\lceil\log_2n\rceil+2$, so that $n\le2^{M-2}$. Let $\kappa$ be the integer with
\[
2(M+2)\ \le\ 2^\kappa\ <\ 4(M+2),\qquad\text{and let}\qquad x_0=2^{-\kappa}\ >\ \frac1{4(M+2)} .
\]

\paragraph{The tree.}
Consider a complete binary tree of depth $M$. Its $2^M$ leaves are ordered from left to right. The \emph{size} of a node is the number of leaves below it, so a node at depth $d$ has size $2^{M-d}$. Each node $v$ has a value in $\{0\}\cup\{\pm2^kx_0:0\le k\le\kappa\}$. A node with value $\pm2^kx_0$ is \emph{in state $k$}, and a node with value $0$ is a \emph{zero node}. Every inner node $v$ has a uniform random sign $\varepsilon_v\in\{-1,1\}$, and all these signs are independent. The values of the children of $v$ are as follows.
\begin{itemize}
\item If $v$ is a zero node, the left child has value $\varepsilon_vx_0$ and the right child $-\varepsilon_vx_0$.
\item If $v$ has value $y$ and is in state $k<\kappa$, one child has value $2y$ and the other child has value $0$. The child with value $2y$ is the left one if $\varepsilon_v=1$ and the right one if $\varepsilon_v=-1$.
\item If $v$ has value $y=\pm1$ (state $\kappa$), both children have value $y$.
\end{itemize}
The value of the root is independent of all $\varepsilon_v$. The root is a zero node with probability $1/3$, it is in state $k$ with probability $2^{-k}/3$ for $0\le k<\kappa$, and it is in state $\kappa$ with the remaining probability $2^{1-\kappa}/3$. If the root is nonzero, its sign is uniform and independent of its state.

In all cases the value of a node is the average of the values of its children. By induction, the value of a node of size $S$ is the average of the values of the $S$ leaves below it. In particular, the leaves below a zero node have sum $0$.

\paragraph{The sequence.}
Take two independent copies of this tree and arrange their $2\cdot2^M$ leaves in a cycle, first the leaves of one tree and then those of the other. Choose a uniform random position $U$ on the cycle, independent of the trees, and let $D_s$ be the value of the leaf at position $U+s$ for $s=1,\dots,n$.

For a fixed $s$ the position $U+s$ is uniform on the cycle and independent of all values. So the leaf at round $s$ is a uniform leaf of a tree, independent of the values in the trees. Moreover, since $n\le2^{M-2}$, all $n$ rounds cover less than one tree length.

\section{Three lemmas}

\begin{lemma}[Occupancy]\label{lem:occ}
Let $v$ be a node at depth $d\le M$ and let $0\le k<\kappa$. Then $v$ is in state $k$ with probability at least $2^{-k}/6$.
\end{lemma}

\begin{proof}
On the path from the root to $v$ the states form a Markov chain with $d$ steps. From a zero node it moves to state $0$. From state $k<\kappa$ it moves to state $k+1$ or to a zero node, each with probability $1/2$. State $\kappa$ is absorbing.

Compare this with the \emph{uncapped} chain on $\{\text{zero},0,1,2,\dots\}$, in which the rule for $k<\kappa$ holds for all $k\ge0$, started from the law
\[
\Pr[\text{zero}]=\tfrac13,\qquad\Pr[\text{state }k]=\tfrac13\,2^{-k}\quad(k\ge0).
\]
This is a stationary law, since $\frac13\cdot1=\frac13$ for state $0$, $\frac12\cdot\frac13\,2^{-k}=\frac13\,2^{-(k+1)}$ for state $k+1$, and $\frac12\sum_{k\ge0}\frac13\,2^{-k}=\frac13$ for zero. The two chains can be coupled so that they agree until the uncapped chain first reaches a state $\ge\kappa$; from then on the original chain stays in state $\kappa$. Let $A$ be the event that the uncapped chain reaches a state $\ge\kappa$ within $d$ steps. Then either it starts in such a state, or at some step $i\in\{1,\dots,d\}$ it is in state $\kappa$. By stationarity,
\[
\Pr[A]\ \le\ \frac{2^{1-\kappa}}3+d\,\frac{2^{-\kappa}}3\ \le\ \frac{(M+2)\,2^{-\kappa}}3\ \le\ \frac16 .
\]
Suppose that $A$ occurs and that the uncapped chain is in state $k<\kappa$ after $d$ steps. Then it has returned to zero after its first visit to a state $\ge\kappa$. Conditionally on the history up to this return, the probability of being in state $k$ after $d$ steps is at most $2^{-k}$, because the last $k$ steps must all be doublings. So the probability that $A$ occurs and the uncapped chain ends in state $k$ is at most $\Pr[A]\,2^{-k}$. Hence the original chain is in state $k$ after $d$ steps with probability at least
\[
\frac{2^{-k}}3-\Pr[A]\,2^{-k}\ \ge\ 2^{-k}\Big(\frac13-\frac16\Big)=\frac{2^{-k}}6 .\qedhere
\]
\end{proof}

\paragraph{Runs and hidden nodes.}
Let $v$ be a node in a state $k<\kappa$. Follow the path from $v$ towards the root as long as the nodes are nonzero. The last nonzero node on this path is the \emph{top} of $v$. It is either the root or a child of a zero node. We call $v$ \emph{hidden} if its top is the root or a left child.

\begin{lemma}[Hidden nodes]\label{lem:hidden}
Let $0\le d\le M$ and $0\le k<\kappa$, and let $v$ be a uniform random node at depth $d$, independent of the values. Then $v$ is in state $k$ and hidden with probability at least $2^{-k}/12$.
\end{lemma}

\begin{proof}
By the rules for the children, given the path to $v$ (that is, the sequence of left and right steps), the law of the sequence of states on the path does not depend on the path. So the steps, which are independent and uniform, are independent of the states. The states determine whether the top is the root and, if not, at which depth it lies. Given the states, the step into the top is a left step with probability $1/2$ if the top is not the root. So, given the states with $v$ in state $k$, $v$ is hidden with probability at least $1/2$. The claim follows from Lemma~\ref{lem:occ}.
\end{proof}

\begin{lemma}[Partial sums]\label{lem:partial}
Let $v$ be a node of size $S$. Conditionally on $v$ being a zero node, the sum of the values of the first $j$ leaves below $v$, and likewise that of the last $j$ leaves, has expected absolute value at most $2Sx_0$, for every $0\le j\le S$.
\end{lemma}

\begin{proof}
Let $v_0=v,v_1,v_2,\dots$ be a path downwards from $v$, and let $a_i$ be the expected absolute value of $v_i$. If $v_i$ is a zero node, $v_{i+1}$ has absolute value $x_0$. If $v_i$ is nonzero, the conditional expected absolute value of $v_{i+1}$ equals the absolute value of $v_i$. So $a_{i+1}\le a_i+x_0$, and $a_i\le i\,x_0$.

If $j=S$, the sum is $0$. If $j<S$, the first $j$ leaves are the disjoint union of the leaf sets of nodes below $v$, with at most one node at each relative depth $i\ge1$, according to the binary expansion of $j$. The node at relative depth $i$ has size $2^{-i}S$, so the sum of its leaves has expected absolute value at most $2^{-i}S\cdot i\,x_0$. The claim follows from $\sum_{i\ge1}i\,2^{-i}=2$. The last $j$ leaves are treated in the same way.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

We bound the expected excess risk on the random instance from below. The window of a non-adaptive learner is independent of the data, so we may condition on it and on the internal randomness of the learner. Hence we fix $(t,w)$ with $0\le t<n$ and $1\le w\le n-t$, and $\hat\ell$ is a fixed function of $D_1,\dots,D_t$.

If $\log_2(M+2)\le4$, there is nothing to prove. So let $M+2>16$. Then $2^\kappa>32$ and $\kappa\ge6$.

\paragraph{The location of the window.}
Let $\mu\ge0$ be the integer with $2^\mu\le w<2^{\mu+1}$. Since $w\le n\le2^{M-2}$, we have $2^{\mu+2}\le2^M$. Let $P$ be the node of size $2^{\mu+2}$ above the first leaf of the window, the leaf at round $t+1$. Let $L$ and $R$ be the left and the right child of $P$, both of size $2^{\mu+1}$. Let $Q$ be the leftmost node of size $\max\{1,2^{\mu-1}\}$ below $R$. So $Q$ is the left child of $R$ if $\mu=0$, and the left child of the left child of $R$ if $\mu\ge1$.

Let $E$ be the event that the window starts at the first leaf of $R$ or at one of the last $\lceil2^{\mu-1}\rceil-1$ leaves of $L$. The position of the first leaf of the window below $P$ is uniform among $2^{\mu+2}$ positions, so
\begin{equation}\label{eq:E}
\Pr[E]=\frac{\lceil2^{\mu-1}\rceil}{2^{\mu+2}}\ \ge\ \frac18 .
\end{equation}
On $E$ let $j\le\lceil2^{\mu-1}\rceil-1$ be the number of leaves of the window in $L$. The window then contains the first $w-j$ leaves after $L$. We have $w-j<2^{\mu+1}$, so the window ends inside $R$. For $\mu\ge1$ we have $w-j\ge2^\mu-2^{\mu-1}+1>2^{\mu-1}$, and for $\mu=0$ we have $w=1$, $j=0$. So the window contains all leaves of $Q$.

\paragraph{The events $G_k$.}
For $3\le k\le\kappa-3$ let $G_k$ be the event that
\begin{itemize}
\item $E$ occurs;
\item $P$ is in state $k$ and hidden;
\item $L$ is a zero node;
\item $Q$ is nonzero.
\end{itemize}
The node $P$ is a uniform node at depth $M-\mu-2$, independent of the values and of the position of the window below $P$, and so of $E$. If $P$ is in state $k$, then $L$ is a zero node if and only if $\varepsilon_P=-1$. In this case $R$ is in state $k+1$. Since $k+2<\kappa$, the node $Q$ is then nonzero if and only if the one ($\mu=0$) or two ($\mu\ge1$) signs $\varepsilon$ on the path from $R$ to $Q$, not including $Q$, are equal to $1$. These signs are independent of each other and of the values of $P$ and of the nodes above it. With~\eqref{eq:E} and Lemma~\ref{lem:hidden},
\begin{equation}\label{eq:G}
\Pr[G_k]\ \ge\ \frac18\cdot\frac{2^{-k}}{12}\cdot\frac12\cdot\frac14\ =\ \frac{2^{-k}}{768} .
\end{equation}

\paragraph{The sum over the window.}
Suppose that $G_k$ occurs, let $x=2^kx_0$, and let $\sigma\in\{-1,1\}$ be the sign of the value of $P$. The value of $R$ is $2\sigma x$. On the path from $R$ to $Q$ the value doubles and the size is halved in each step, so the sum of the leaves below $Q$ equals the sum of the leaves below $R$, which is
\[
\sigma V\quad\text{with}\quad V=2^{\mu+1}\cdot2x=2^{\mu+2}x .
\]
Let $N$ be the sum of the values of all other leaves of the window, so that
\begin{equation}\label{eq:window}
w\bar D=\sigma V+N .
\end{equation}
These other leaves are the last $j$ leaves of $L$ and leaves of $R$ that do not lie below $Q$. The latter exist only for $\mu\ge1$. They are then an initial part of the leaves below the sibling $Q'$ of $Q$, followed, if all leaves of $Q'$ are in the window, by an initial part of the leaves below the right child $R'$ of $R$. The nodes $L$, $Q'$ and $R'$ are zero nodes. If all leaves of $Q'$ are in the window, their sum is $0$. So $N$ is the sum of the last $j$ leaves of the zero node $L$, and of at most one further sum of the first leaves of a zero node, $Q'$ or $R'$, of size at most $2^\mu$. The event $G_k$ and the position of the window do not depend on the signs $\varepsilon$ at $L$, $Q'$, $R'$ and at the nodes below them. So Lemma~\ref{lem:partial} applies under the condition $G_k$ and gives
\begin{equation}\label{eq:N}
\E\big[|N|\,\big|\,G_k\big]\ \le\ 2\cdot2^{\mu+1}x_0+2\cdot2^\mu x_0\ =\ 6\cdot2^\mu x_0\ \le\ 6wx_0 .
\end{equation}

\paragraph{The sign is independent of the past.}
Fix $U$, and with it the node $P$ and the position of the window. We define a map $\varphi$ on the outcomes in $G_k$. Let $T$ be the top of $P$. If $T$ is the root of its tree, $\varphi$ changes the sign of the value of the root. Otherwise $T$ is the left child of a zero node $u$, and $\varphi$ replaces $\varepsilon_u$ by $-\varepsilon_u$. Everything else that is drawn at random stays the same. We compare the values before and after.

If the value $y\ne0$ of a node is replaced by $-y$ and all signs $\varepsilon$ below it are kept, then, by the rules for the children, the values of the nodes below it that are connected to it by a path of nonzero nodes are multiplied by $-1$, and all other values below it stay the same. In particular all states stay the same. So $\varphi$ preserves states, tops and the property of being hidden. It maps $G_k$ to $G_k$, it is its own inverse, and it preserves probabilities, since the sign of the root and $\varepsilon_u$ are uniform and independent of everything else that is drawn. It replaces $\sigma$ by $-\sigma$. Which leaves change their values?
\begin{itemize}
\item \emph{Below $T$.} These are the leaves connected to $T$ by a path of nonzero nodes. The nodes from $T$ down to $P$ are in states less than $\kappa$, and so are the nodes from $P$ down to the parent of $Q$. Each of them has exactly one nonzero child, which is the next node on the path from $T$ to $Q$. So all these leaves lie below $Q$. They are in the window.
\item \emph{Below the sibling of $T$}, if $T$ is not the root. Since $T$ is a left child, the sibling is a right child, and its leaves come after all leaves below $T$. So they come after all leaves of $P$, and after the window.
\end{itemize}
No other leaf changes its value. In the cyclic arrangement the rounds $1,\dots,t$ are the $t<2^{M-2}$ positions immediately before the window. They lie to the left of the window in the same tree, or in the other tree. So $D_1,\dots,D_t$ are the same before and after $\varphi$, and so is the chosen model $\hat\ell$. Also $N$ and $V$ are the same.

\paragraph{The loss on $G_k$.}
Let $\rho$ be the excess risk. Consider an outcome in $G_k$ and its image under $\varphi$. The same model is chosen for both. One of the two outcomes has $\sigma=1$ and the other has $\sigma=-1$. By~\eqref{eq:loss} and~\eqref{eq:window}, if $\hat\ell=\ell_1$, the excess risk in the outcome with $\sigma=-1$ is at least $-\bar D=(V-N)/w\ge(V-|N|)/w$. If $\hat\ell=\ell_2$, the excess risk in the outcome with $\sigma=1$ is at least $\bar D=(V+N)/w\ge(V-|N|)/w$. In the other outcome the excess risk is at least $0$. Since $\varphi$ preserves probabilities, we obtain
\[
\E\big[\rho\,\big|\,G_k\big]\ \ge\ \frac12\cdot\frac{V-\E[|N|\,|\,G_k]}w .
\]
From $w<2^{\mu+1}$ we get $V/w\ge2x$. With~\eqref{eq:N} and $x=2^kx_0\ge8x_0$,
\begin{equation}\label{eq:rho}
\E\big[\rho\,\big|\,G_k\big]\ \ge\ \tfrac12\,(2x-6x_0)\ =\ x-3x_0\ \ge\ \frac x2 .
\end{equation}

\paragraph{Summation.}
The events $G_k$ for different $k$ are disjoint, because the state of $P$ is different. By~\eqref{eq:G} and~\eqref{eq:rho},
\[
\E[\rho]\ \ge\ \sum_{k=3}^{\kappa-3}\frac{2^{-k}}{768}\cdot\frac{2^kx_0}2\ =\ \frac{(\kappa-5)\,x_0}{1536}\ \ge\ \frac{\log_2(M+2)-4}{6144\,(M+2)} .
\]
The last step uses $\kappa\ge\log_2(M+2)+1$ and $x_0>1/(4(M+2))$. This holds for every fixed window and every fixed value of the internal randomness, so it holds for the learner. The average over the random instance is at least the stated bound. So there is a fixed sequence $D\in[-1,1]^n$ on which the expected excess risk of the learner is at least this bound.

\paragraph{Large $n$.}
Let $n\ge2^{60}$ and $\lambda=\log_2n$. Then $M+2\ge64$, so $\log_2(M+2)-4\ge\frac13\log_2(M+2)\ge\frac13\log_2\lambda$. Also $M+2\le\lambda+5\le\frac{13}{12}\lambda$. The bound is therefore at least
\[
\frac{\log_2\lambda}{3\cdot6144\cdot\frac{13}{12}\,\lambda}=\frac{\log_2\lambda}{19968\,\lambda}\ \ge\ \frac{\log_2\log_2n}{20000\,\log_2n} .
\]
This completes the proof of Theorem~\ref{thm:main}.\qed

\section{Proof of Corollary~\ref{cor:theta}}

Write $a=\log_2\log_2m\ge0$, $b=\log_2\log_2n\ge1$ and $\lambda=\log_2n\ge2$.

\emph{Upper bound.} The excess risk is at most $1$, and the algorithm of~\cite[Theorem~1]{src}, which is non-adaptive, has expected excess risk $O((a+b)/\lambda)$.

\emph{Lower bound.} By~\cite[Theorem~2, case~(1)]{src}, $\Rna_n(m)=\Omega(\min\{a/\lambda,1\})$. We show that also $\Rna_n(m)=\Omega(b/\lambda)$. For $n\ge2^{60}$ this is Theorem~\ref{thm:main}. For $4\le n<2^{60}$ we have $b/\lambda\le1$, and it suffices to give a positive constant as a lower bound. Use the class of Section~\ref{sec:prelim} and let $D_1,\dots,D_n$ be independent uniform signs. For a fixed window the model is independent of $\bar D$, whose law is symmetric. So by~\eqref{eq:loss} the expected excess risk is at least $\frac12\E|\bar D|$. For the sum $Y$ of $w$ independent uniform signs, $\E Y^2=w$ and $\E Y^4\le3w^2$, and H\"older's inequality gives $\E|Y|\ge(\E Y^2)^{3/2}(\E Y^4)^{-1/2}\ge\sqrt{w/3}$. Hence the expected excess risk is at least $1/(2\sqrt{3w})\ge1/(2\sqrt{3n})>2^{-32}$ on average over $D$, and so also for some fixed sequence.

Together, $\Rna_n(m)$ is at least a constant times
\[
\max\Big\{\min\Big\{\frac a\lambda,1\Big\},\min\Big\{\frac b\lambda,1\Big\}\Big\}\ \ge\ \frac12\min\Big\{\frac{a+b}\lambda,\,1\Big\} .
\]
\qed

\section{Discussion}

\paragraph{Where the factor $\log\log n$ comes from.}
In the instance of Section~\ref{sec:inst} the excess risk of a non-adaptive learner is collected from $\kappa-5$ sizes $2^kx_0$ of the average difference between the two models on the block $P$, from $8x_0$ to $2^{\kappa-3}x_0=1/8$. Each of them contributes the same amount, of order $x_0$, which is of order $1/\log n$. Their number is of order $\log_2(1/x_0)$, and this gives the factor $\log\log n$. The upper bound of~\cite{src} shows that no instance can do better by more than a constant factor against the best non-adaptive learner.

\paragraph{Learners that choose the window from the data.}
The proof uses that the window is independent of the values in the tree, so that it lies in a hidden block of every scale with the right probability. A learner that chooses the window from the data can use the information that it has seen. Suppose, for example, that it knows the positions of the blocks of the tree. If the left child of a node has value $\pm2^ix_0$ with $1\le i<\kappa$, then its right sibling has value $0$, and both models have the same average loss on the block of the sibling. If the left child has value $\pm1$, the sibling has value $0$ or the same value, and the model that was better on the left block is optimal on the right block. In both cases the learner can act without excess risk after it has seen such a left child. The instance is therefore tailored to non-adaptive learners. For learners that choose the window from the data, with two models, the order of the minimax excess risk between $1/\log n$ and $\log\log n/\log n$ remains open.

\paragraph{Constants.}
We did not optimize the constants. The bound of Theorem~\ref{thm:main} is positive only for $n>2^{12}$, and its numerical value is small. The hard sequence depends on $n$ and on the learner; the random instance itself depends only on $n$.

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{src} M.~Qiao, G.~Valiant. Exponential weights algorithms for selective learning. Conference on Learning Theory (COLT), 2021. arXiv:2106.15662.
\bibitem{look} N.~Brukhim, N.~Cesa-Bianchi, C.~Ciliberto. Lookahead identification in adversarial bandits: accuracy and memory bounds. arXiv:2603.00803 (2026).
\bibitem{QV19} M.~Qiao, G.~Valiant. A theory of selective prediction. Conference on Learning Theory (COLT), 2019.
\bibitem{Dru} A.~Drucker. High-confidence predictions under adversarial uncertainty. ACM Transactions on Computation Theory 5(3):12, 2013.
\end{thebibliography}
\end{document}